\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{bracerighttp}{23AB}
  \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{bracerightbt}{23AD}
  \pdfglyphtounicode{braceex}{23AA}
\fi
\usepackage{xcolor}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{A single formal disc test}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={A Single Formal Disc Test for Morphisms from Seminormalizations},
  pdfkeywords={seminormalization, specialization, formal arcs, ultraproducts}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\NN}{\mathbb N}

\newcommand{\PP}{\mathbb P}
\newcommand{\AAf}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\sn}{\mathrm{sn}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\fld}{\mathrm{fld}}
\newcommand{\perf}{\mathrm{perf}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\Gen}{\operatorname{Gen}}
\newcommand{\Ass}{\operatorname{Ass}}
\newcommand{\Nat}{\operatorname{Nat}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{\vspace{-29pt}A Single Formal Disc Test for Morphisms\\from Seminormalizations}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{\vspace{-25pt}}
\maketitle
\vspace{-8pt}
\begin{abstract}
For schemes of finite type over a field $K$, we characterize the
natural rules on field-valued points induced by morphisms from
the seminormalization. It suffices to test the two ends of arcs
over $\overline K[[t]]$, in every characteristic. Over a perfect
field, the entire field category can be replaced by one algebraically
closed field with its automorphisms. For separated targets we describe the finite
intermediate scheme that recovers the values at selected generic
images and all closed points. We obtain a least finite set of additional
generic images for recovery of the morphism, and a criterion using
curves in positive characteristic. Agreement with the prescribed
rule outside the tested points is a separate condition. We
characterize finite stratifications by morphisms using a single
ultrapower of $\overline K$.
\end{abstract}

\noindent\textbf{Keywords.} Seminormalization, formal arcs, specialization, purely inseparable extensions, ultraproducts.

\noindent\textbf{2020 Mathematics Subject Classification.} 14A15, 14E18, 13F45, 03C20.

\section{Introduction}

Let $X,Y$ be schemes of finite type over a field $K$. A rule
$f_F:X(F)\to Y(F)$, natural for all embeddings of $K$-fields,
can assign values independently at different scheme points. We
ask when a prescribed rule comes from a morphism, allowing the
source to be replaced by its seminormalization $X^{\sn}$.

Fix an algebraic closure $\Omega$ of $K$ and put
\[
       A=\Omega[[t]],\qquad L=\Omega((t)),\qquad C=\overline L .
\]
An arc $a\in X(A)$ has endpoints $a_\eta\in X(L)$ and
$a_0\in X(\Omega)$. We say that $f$ passes the test at $a$ if
\begin{equation}\label{eq:test}
 \text{there exists } b\in Y(A)\text{ with }
 b_\eta=f_L(a_\eta)\quad\text{and}\quad b_0=f_\Omega(a_0).
\end{equation}
For proper $Y$ this asks for compatibility with specialization.
For a nonproper target the existence of the extension is essential.

\begin{theorem}[One disc]\label{thm:disc}
For $K,X,Y$ as above, a natural rule comes from a unique
morphism $X^{\sn}\to Y$ over $K$ if and only if it passes
\eqref{eq:test} for every $a\in X(A)$.
\end{theorem}

The ring is fixed and the arcs vary. The theorem requires neither
irreducibility of $X$ nor properness or separatedness of $Y$.
For a second formulation let $j_\eta,j_0:A\to C$ be the inclusion
through $L$ and evaluation at zero followed by $\Omega\subset C$.

\begin{theorem}[Two test algebras]\label{thm:two}
If $K$ is perfect, $\Hom_K(X^{\sn},Y)$ is naturally in bijection
with pairs of set maps
\[
  u:X(A)\longrightarrow Y(A),\qquad
  v:X(C)\longrightarrow Y(C)
\]
such that $v$ is $\Aut_K(C)$-equivariant and
$vX(j_i)=Y(j_i)u$ for $i=\eta,0$. For arbitrary $K$ the same
pairs compute
$\Hom_{k}((X_k)^{\sn},Y_k)$, where $k=K^{\perf}$ is the perfect
closure of $K$ in $\Omega$.
\end{theorem}

In positive characteristic equivariance alone permits purely
inseparable coordinates. An arc with a prescribed first coefficient
will exclude these over a perfect base. Over an imperfect field
no fixed finite list of reduced test algebras suffices uniformly,
even for normal affine sources (Proposition~\ref{prop:imperfect}).

\paragraph{Partial information.}
The generic image of an arc is the image of $a_\eta$ in $|X|$.
Its dimension is $\trdeg_K\kappa(x)$ if this point is $x$.
For a separated target, tests at all component generic points
force a finite universal homeomorphism over $X_{\red}$ from the
closure of the graph. In characteristic zero this already recovers
a morphism from $X^{\sn}$ and all closed values. In positive
characteristic, residue extensions can persist. We identify exactly
what an arbitrary selection of additional generic images gives
(Theorem~\ref{thm:partial}), the least finite correction for a fixed
separated source (Theorem~\ref{thm:finite}), and the effect of testing
a whole dimension (Theorem~\ref{thm:layer}). Throughout, recovering
the morphism and recovering every entry of the rule are distinct
questions. The last section treats rules given by morphisms on
finitely many strata.

\paragraph{Related work.}
Ross characterizes functions by variation along discrete valuation
rings \cite{Ross,RossCorr}. His thesis treats complete DVRs for
functions and gives a morphism criterion using fields and DVRs
\cite[Theorem~3.1.9 and Corollary~3.1.13]{Thesis}.
For separated schemes of finite type over a Nagata base, Huber
and Kelly identify the valuative extension of a representable
presheaf with evaluation on the seminormalization
\cite[Proposition~6.14]{HK}. Bernard studies the corresponding
continuous rational functions for complex varieties \cite{Bernard}.
Here we fix both the residue field and the disc, restrict which
generic images may be tested, and in Theorem~\ref{thm:two} also
restrict the field data.

The residue conditions used below belong to the gluing theory of
Traverso \cite{Traverso} and Leahy and Vitulli
\cite[Proposition~1.9 and Theorems~1.12--1.13]{LV}.
Bernard's relative construction imposes such conditions along
a subfunctor of the spectrum \cite{Relative}. Our point sets can
be arbitrary on a fixed scheme. We use the gluing description to
turn the choice of generic images into an exact criterion for the
disc test. For an integral complex variety an arc with generic
image the generic point is a fat arc in the terminology of
Ishii \cite[Definition~2.4]{Ishii}.

\section{Field rules and arcs with given centre}\label{sec:arc}

Write $X_{\fld}$ for the functor on $K$-fields. There is a bijection
\begin{equation}\label{eq:prod}
  \Nat(X_{\fld},Y_{\fld})\ \simeq\
                    \prod_{x\in|X|}Y(\kappa(x)).
\end{equation}
Evaluate a rule on the canonical input at $x$ and write the value
as $f_x$. Every field point with image $x$ specifies an embedding
of $\kappa(x)$ into its field. Extension along this embedding gives
the inverse to \eqref{eq:prod}. Equality of two field points can
always be checked after a field extension, using a common affine
chart. Since fields and the disc are reduced, we can replace $X$
and $Y$ by their reductions. We write $X^{\sn}=(X_{\red})^{\sn}$.
In this setting $X^{\sn}\to X_{\red}$ is the largest intermediate
cover in the normalization that is bijective on points and
preserves residue fields. Maps from seminormal schemes, in
particular from spectra of fields and normal domains, lift to
$X^{\sn}$ uniquely \cite{SN}.

The special image on $X$ of any arc is closed, since $\Omega/K$
is algebraic. If the generic image is closed as well, the arc
factors through that reduced closed point. Indeed its ideal
vanishes over $L$ and $A\hookrightarrow L$ is injective. The
residue field maps into $\Omega$ since every element of $L$
algebraic over $K$ belongs to $\Omega$. Thus such tests are
automatic. For any arc the extension in \eqref{eq:test}, if it
exists, is unique. Two candidates land in a common affine
neighbourhood of their common special image and agree over $L$.

\begin{lemma}[Independent series]\label{lem:series}
For every $r\ge1$ there are $h_1=t,h_2,\ldots,h_r\in t\Omega[[t]]$
algebraically independent over $\Omega$.
\end{lemma}
\begin{proof}
Let $k_0$ be the prime field. Choose the series successively in
$t k_0[[t]]$. This set is uncountable, and the elements algebraic
over the field generated over $k_0$ by a finite list form a
countable set. Independence persists over $\Omega$. Expand the
finitely many coefficients of a putative relation in a $k_0$-basis
of their span and compare coefficients of every power of $t$.
This gives relations over $k_0$, all trivial.
\end{proof}

\begin{lemma}[Prescribed centre]\label{lem:arc}
If $Z$ is integral of finite type over $K$, every $z\in Z(\Omega)$
is the special point of an arc over $A$ with generic image the
generic point of $Z$.
\end{lemma}
\begin{proof}
Work on an affine neighbourhood of $z$ and take a reduced
irreducible component of $Z_\Omega$ through $z$. It dominates
$Z$, by flat going down, and has dimension $r=\dim Z$ since
$\Omega/K$ is algebraic. If $r=0$ use the constant arc.
Let $R$ be the local ring of this component at $z$. Choose a
system of parameters $v_1,\ldots,v_r$ in $R$ and consider
\[
 B=\Omega[[V_1,\ldots,V_r]]\longrightarrow\widehat R,
                \qquad V_i\longmapsto v_i .
\]
This map is finite. Lifts of an $\Omega$-basis of $R/(v_1,\ldots,v_r)$
generate by successive approximation, since the parameter ideal
is primary for the maximal ideal. Injectivity follows since
$\dim\widehat R=r$, whereas every nonzero proper quotient of $B$
has smaller dimension.

Send $V_i$ to $h_i$ from Lemma~\ref{lem:series}. This maps $B$
onto $A$. By lying over, a prime of $\widehat R$ above the kernel
gives a local domain finite over and containing $A$. Its
normalization is the integral closure of $A$ in a finite extension
of $L$. It is finite even for inseparable extensions because $A$
is Nagata \cite{Complete}. It is local by henselianity and hence
a complete DVR with residue field $\Omega$. Expansion in a
uniformizer $w$ identifies it with $\Omega[[w]]$ over $\Omega$.

The map from $R$ is local and the images of the $v_i$ are still
algebraically independent over $\Omega$. Thus the generic image
on the finite type component has dimension at least $r$, so is
its generic point. Renaming $w$ as $t$ gives the required arc.
We only used independence on the original parameters. The
substitution on the completed ring need not be injective.
\end{proof}

\section{The scheme determined by the tested points}\label{sec:partial}

Assume in this section that $Y$ is separated. We take $X$ reduced.
Let $X_{\cl}$ denote its closed points and $\Gen X$ its component
generic points. Fix a set
\[
 X_{\cl}\cup\Gen X\ \subseteq\ T\ \subseteq\ |X|.
\]
The $T$-test consists of \eqref{eq:test} for all arcs with generic
image in $T$. Including closed points costs no tests. No
constructibility of $T$ is assumed.

\subsection{Residue conditions in the normalization}

The normalization $\nu:\widetilde X\to X$ is finite \cite{Norm}.
On an affine open $U=\Spec R$ let $\widetilde R$ be its normalized
ring. In $\widetilde R$ set
\begin{equation}\label{eq:glue}
 \B_T(U)=\left\{b\in\widetilde R:
   \big(b(q)\big)_{q\mid x}\in
   \operatorname{im}\left(\kappa(x)\longrightarrow
         \prod_{q\mid x}\kappa(q)\right)
                     \text{ for every }x\in T\cap U\right\}.
\end{equation}
Here $q$ runs over points of $\widetilde X$ above $x$.
The condition asks for a single residue in the original field,
common to all branches. These algebras are finite $R$-modules
and localize. Indeed if $b/h^m$ satisfies the condition on $D(h)$,
then $hb$ satisfies it on $U$, being zero over $V(h)$. Define
\[
 X_T=\Spec_X\B_T,\qquad
 T_0=X_{\cl}\cup\Gen X,\qquad
 \B_0=\B_{T_0},\qquad \B_*=\B_{|X|}.
\]

\begin{lemma}[Gluing at selected points]\label{lem:glue}
The projection $X_T\to X$ is a finite universal homeomorphism
inducing isomorphisms on residue fields at $T$. Among reduced
finite birational covers with these properties, $X_T$ has the
largest algebra inside $\nu_*\OO_{\widetilde X}$. Moreover
$X_{|X|}=X^{\sn}$. In characteristic zero all $X_T$ equal
$X^{\sn}$.
\end{lemma}
\begin{proof}
At $x\in T$ evaluation gives a common map to $\kappa(x)$.
Every prime of $\B_T$ over $x$ lifts to the normalization, so is
the kernel of this map, with residue field $\kappa(x)$ after
localization. In particular every geometric closed fibre has a
single geometric point. The complement of the diagonal in
$X_T\times_X X_T$ has no $\Omega$-points. A nonempty finite
type $K$-scheme has an $\Omega$-point, so this complement is empty.
The diagonal criterion \cite{Rad} gives universal injectivity.
Finiteness and surjectivity now give a universal homeomorphism.

Any such reduced finite birational cover has its algebra in the
total ring of fractions, hence in the normalization. The prescribed
residues put that algebra in \eqref{eq:glue}. When $T=|X|$ this
is the largest subintegral intermediate algebra, the usual
seminormalization \cite{Traverso,LV,SN}. Here subintegral means
integral, bijective on points and inducing residue field
isomorphisms. In characteristic zero all the purely inseparable
residue extensions of $X_T\to X$ are trivial.
\end{proof}

\begin{theorem}[Exact partial test]\label{thm:partial}
A natural field rule $f$ passes the $T$-test if and only if there
is a unique morphism $g:X_T\to Y$ agreeing with $f_x$ at all
$x\in T$, via the residue identifications of Lemma~\ref{lem:glue}.
More precisely the set of passing rules is naturally in bijection with
\begin{equation}\label{eq:class}
   \Hom_K(X_T,Y)\ \times\!
          \prod_{x\in |X|\setminus T}Y(\kappa(x)).
\end{equation}
\end{theorem}
\begin{proof}
Choose an open immersion $Y\hookrightarrow\overline Y$ into a
proper $K$-scheme by compactification \cite{Nagata}. For each
$\xi\in\Gen X$ take the closure of $(\xi,f_\xi)$ in
$X\times_K\overline Y$. Let $\Gamma$ be the reduced union of
these closures. The projection $\pi:\Gamma\to X$ is proper and
surjective. On each component the generic pair spreads to a
section over a dense open, with closed graph there. Removing the
other components shows that $\pi$ is birational.

Let $z\in\Gamma(\Omega)$ lie over $x\in X(\Omega)$. Apply
Lemma~\ref{lem:arc} on a graph component through $z$ and project
the resulting arc to $X$. Its generic image is some $\xi\in\Gen X$.
By \eqref{eq:prod} the second projection at the generic end has
the prescribed value. The tested extension to $Y$ and the
second projection to $\overline Y$ agree over $L$, hence agree
over $A$ by separatedness of $\overline Y$. Thus
\begin{equation}\label{eq:graph}
             z=(x,f_\Omega(x)).
\end{equation}
In particular $\Gamma$ misses the boundary, since otherwise its
intersection with $X\times_K(\overline Y\setminus Y)$ would
have an $\Omega$-point. The same diagonal argument as above
gives universal injectivity of $\pi$. Its fibres are finite on
underlying spaces, so properness makes it finite \cite{Finite}.
No reducedness of the fibres is being asserted.

For any $s\in T$ let $\Gamma_s$ be the reduced closure of
$(s,f_s)$ in $X\times_K\overline Y$. For every $\Omega$-point
of $\Gamma_s$, the arc lemma applied on $\Gamma_s$ gives an arc
whose projection has generic image $s$. Its special pair is
again as in \eqref{eq:graph}. Every such pair belongs to $\Gamma$
by surjectivity on geometric closed fibres. It follows that
$\Gamma_s\subseteq\Gamma$ by closed-point density and reducedness.
In particular the fibre at $s$ has a $\kappa(s)$-point, so its
unique residue field is $\kappa(s)$. Lemma~\ref{lem:glue} gives
$X_T\to\Gamma$ over $X$. The second projection gives $g$.
Agreement on component generic points gives uniqueness by
reducedness of $X_T$ and separatedness of $Y$.

Conversely, the generic end of a tested arc lifts to $X_T$ by
the residue condition. The lift extends to $A$ by properness of
$X_T\to X$, and its special end is the unique lift of $a_0$.
Composition with $g$ proves \eqref{eq:test}. Both endpoints use
only entries of \eqref{eq:prod} indexed by $T$, proving
\eqref{eq:class}.
\end{proof}

Taking $T=|X|$ proves Theorem~\ref{thm:disc} for separated
targets. For integral $X$ of dimension $d$ write
$X_{(j)}=\{x:\trdeg_K\kappa(x)=j\}$. If
$d\in J\subseteq\{1,\ldots,d\}$ put
\begin{equation}\label{eq:TJ}
 T_J=X_{\cl}\cup\bigcup_{j\in J} X_{(j)} .
\end{equation}
In characteristic zero the first factor of \eqref{eq:class} is
always $\Hom_K(X^{\sn},Y)$. In particular dominant arcs alone
recover the morphism and every closed value. Existence of some
rule passing these tests is equivalent to existence of a morphism,
since a morphism supplies a full rule.

\begin{example}[An omitted generic image]\label{ex:omit}
On $X=\AAf^d_K$ with $Y=\PP^1_K$, change the constant zero rule
to $1$ at just the generic point of a fixed positive-dimensional
coordinate plane. Every test omitting this point passes, even
if all other generic images are tested. A morphism agreeing on
closed points would be zero. This also works for the whole
$d$-plane and shows why agreement of a prescribed rule requires
every positive dimension in general.
\end{example}

\subsection{Full tests without separatedness}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:disc}]
Allow $Y$ to be nonseparated and suppose all tests pass. Write
$\phi:|X|\to|Y|$ for the image map of the rule and fix a finite
affine open cover $V_1,\ldots,V_n$ of $Y$. We first show that $f$
is given by morphisms on finitely many reduced locally closed
strata.

Let $Z\subset X$ be integral closed with generic point $\zeta$.
Spread $f_\zeta$ to $h:U\to Y$ on a dense open in $Z$, shrinking
so that $h(U)$ lies in every $V_i$ containing $\phi(\zeta)$.
For a closed $z\in U$ take an arc from $\zeta$ to an $\Omega$-lift
of $z$. A chart $V_i$ containing $\phi(z)$ contains the entire
tested extension and hence $\phi(\zeta)$. Comparing with $h$
inside $V_i$ gives $h(z)=f_z$ after extension to $\Omega$, hence
over $\kappa(z)$. For any $s\in U$, apply this same closed-point
argument to the reduced closure of $s$ in $U$ and a spread of $f_s$.
The two spreads agree at all closed points on their common open.
The diagonal is an immersion, so the agreement locus is
constructible. Any nonempty constructible complement would
contain a closed point. The maps thus agree at all points and
hence as morphisms by reducedness in common affine charts. In particular $h(s)=f_s$.
Noetherian induction, starting on disjoint dense opens of the
components, gives the asserted stratification.

For closed $D\subseteq Y$, the inverse image $E=\phi^{-1}(D)$ is
therefore constructible. If $s\in E$, every closed specialization
of $s$ belongs to $E$ by the arc lemma and \eqref{eq:test}.
The generic points of the components of $\overline E$ belong to
$E$ by constructibility. Thus $\overline E\setminus E$ has no
closed point and is empty. This proves continuity.

On each open $\phi^{-1}(V_i)$ all tested extensions land in $V_i$
because their special images do. Apply the separated result there
and use that seminormalization restricts to opens, also clear
from \eqref{eq:glue}. The maps agree on overlaps in the common
charts by their field values, and glue uniquely. Conversely
each arc lifts uniquely to $X^{\sn}$ since $A$ is normal
\cite{SN}. Composing with the morphism proves the test.
\end{proof}

\begin{corollary}\label{cor:all}
On the full category of all $K$-fields and the single additional
$K$-algebra $A$, natural transformations from $X$-points to
$Y$-points are canonically $\Hom_K(X^{\sn},Y)$.
\end{corollary}
\begin{proof}
The maps $A\to L$ and $A\to\Omega$ impose \eqref{eq:test} and determine
the value at each arc. The unique lifts from fields and from $A$
to the seminormalization commute with every arrow by uniqueness.
\end{proof}

\section{How many generic images are needed?}\label{sec:finite}

We return to separated targets and reduced $X$. The following
question concerns recovery of a morphism agreeing on the tested
entries. No agreement outside $T$ is required.

\subsection{The least finite choice}

Consider the finite set of associated points
\begin{equation}\label{eq:E}
      E_X=\Ass_X(\B_0/\B_*).
\end{equation}
The associated-prime method of Leahy and Vitulli
\cite[Theorems~1.12--1.13]{LV} applies to the seminormal extension
$\B_*\subseteq\B_0$. We give the argument directly on $X$
to track necessity for finite selections and for morphism tests.

\begin{theorem}[Least finite correction]\label{thm:finite}
The set $E_X$ contains neither closed points nor component
generic points. For any finite $S\subseteq |X|$ put $T=T_0\cup S$.
Then
\[
             X_T=X^{\sn}\quad\Longleftrightarrow\quad E_X\subseteq S .
\]
If $X$ is separated, these conditions are also equivalent to
the following property of $T$. For every separated finite type
target and every rule passing the $T$-test there is a morphism
from $X^{\sn}$ agreeing with the rule at all points of $T$.
\end{theorem}
\begin{proof}
Work on an affine open $U=\Spec R$ and denote the rings of
sections by $B_0,B_*,B_T$. The cyclic module of a class
$[b]\in B_0/B_*$ with prime annihilator $\mathfrak p$ has support
$V(\mathfrak p)$. Off this set $b$ has rational residue, that
is, the common residue required in \eqref{eq:glue}. We claim
that $b$ cannot have rational residue at $\mathfrak p$.
Otherwise write that residue as $c/d$ with $c,d\in R$ and
$d\notin\mathfrak p$. Then $db-c$ vanishes at the unique point
of $\Spec B_0$ over $\mathfrak p$. Since $\Spec B_0\to U$ is a
homeomorphism, it vanishes over all of $V(\mathfrak p)$. Thus
$db$ has rational residue everywhere and belongs to $B_*$,
contradicting the annihilator. This proves the claim and excludes
$T_0$ from $E_X$.

If $B_T/B_*$ is nonzero it has an associated prime, also associated
to $B_0/B_*$. A representative in $B_T$ contradicts the claim
when $E_X\subseteq S$. Conversely suppose $\mathfrak p$ represents
an omitted associated point and take $[b]$ as above. For each
$\mathfrak q$ in $S\cap U\cap V(\mathfrak p)$ choose an element
of $\mathfrak q\setminus\mathfrak p$ and let $h$ be their product,
or $1$ if the list is empty. Then $hb\in B_T$ and $[hb]\ne0$.
This is where finiteness of $S$ enters.

If the algebras agree, apply Theorem~\ref{thm:partial}. For
necessity with separated $X$ take $Y=X_T\amalg\Spec K$.
Use the canonical lifts at $T$ and the isolated point elsewhere.
The inclusion $X_T\to Y$ shows that the test passes. A morphism
from $X^{\sn}$ agreeing on $T$ must land in $X_T$ and be over $X$,
by agreement on component generic points. On algebras its map
is the identity in the total ring of fractions, forcing
$\B_T\subseteq\B_*$. This proves necessity.
\end{proof}

The theorem counts generic images, not individual arcs. For
each selected image all centres and branches remain available.

\subsection{Testing an entire dimension}

In characteristic $p>0$, a nontrivial purely inseparable residue
extension can be detected below the point where it occurs. We
give the argument also over imperfect ground fields.

\begin{lemma}[Detecting a residue extension]\label{lem:detect}
Let $W\to X$ be a finite universal homeomorphism inducing
isomorphisms on residue fields at all closed points. Suppose
a residue extension is nontrivial at a point $s$ of dimension
$r>1$. For each $1\le m<r$ there is a point of dimension $m$
in $\overline{\{s\}}$ with nontrivial residue extension.
\end{lemma}
\begin{proof}
Write $Z=\overline{\{s\}}_{\red}$ and $F=K(Z)$. The characteristic
is $p>0$. In the extension above $s$ choose $\alpha$ with
$\alpha^p=f\in F\setminus F^p$, by taking a suitable power of
an element outside $F$. On a dense affine open $\Spec R$ of $Z$
we can assume $f\in R$ and $\alpha$ regular on its reduced
preimage, with $\alpha^p=f$. Indeed the reduced preimage is
integral and the projection is a homeomorphism.

After further localization there is an \emph{absolute} derivation
$D:R\to R$ satisfying $D(f)=1$. Here is a justification that
does not assume $K$ has finite imperfection degree. In $F$ the
element $f$ extends to a $p$-basis, giving a derivation
$F\to F$ sending $f$ to $1$ \cite{PBasis}. Present
$R=K[x_1,\ldots,x_n]/(g_1,\ldots,g_h)$ and fix a polynomial
representative of $f$. Expand all coefficients in these finitely
many polynomials using a $p$-basis of $K$ over $K^p$. Only finitely
many basis elements occur. On $K$ keep the original derivation
into $F$ on those elements and set its values on the other basis
elements to zero. Keep the values on the $x_i$. These choices
still kill the $g_i$ and send $f$ to $1$. Inverting denominators
of the finitely many specified values makes this a derivation of
the localized ring, by the quotient rule.

Choose a regular closed point $z$ in this open \cite{Regular}.
In $R_z$ lift the residue of $\alpha$ to $b$, possible by the
hypothesis at $z$. Then
\[
                u=f-b^p\in\mathfrak m_z,\qquad D(u)=1 .
\]
As $D(\mathfrak m_z^2)\subseteq\mathfrak m_z$, the element $u$
extends to a regular system of $r$ parameters. Kill $r-m$ of
the other parameters. The quotient is a regular local domain
of dimension $m$, corresponding to an $m$-dimensional point
of $Z$ since $z$ is closed. In its fraction field the valuation
at the prime $(u)$ gives $u$ value one. Thus the image of $f$
cannot be a $p$th power there, since subtracting $b^p$ would
make $u$ one. The image of $\alpha$ supplies a root in the
residue extension above that point.
\end{proof}

\begin{theorem}[Dimensions of the tested images]\label{thm:layer}
Fix $m\ge1$. If $T$ contains $T_0$ and every point of dimension $m$,
then $X_T\to X$ induces residue field isomorphisms in all
dimensions at least $m$. In particular $m=1$ gives $X_T=X^{\sn}$.
For integral $X$ and $T_J$ as in \eqref{eq:TJ}, putting $m=\min J$
therefore forces rational residues in all dimensions at least
$m$, whereas the entries outside $T_J$ remain independent as in
\eqref{eq:class}.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:detect} to $X_T\to X$. The assertion about
the entries of the rule follows from \eqref{eq:class}.
\end{proof}

\begin{example}[A purely inseparable obstruction]\label{ex:pinch}
Take $K$ perfect of characteristic $p>0$ and $1\le r<m\le d$.
Put
\[
 B=K[x_1,\ldots,x_{d-r},y,z_2,\ldots,z_r],\quad
 I=(x_1,\ldots,x_{d-r})B,\qquad
 R=K[y^p,z_2,\ldots,z_r]+I .
\]
The $z$-list is empty for $r=1$. The ring $R$ is generated by
$y^p$, the $z_j$ and the $x_i y^h$ for $0\le h<p$. Its
normalization is $B$, since $y$ is integral and $y=(x_1 y)/x_1$
in the fraction field. The map is an isomorphism off $V(I)$ and radicial
since $B^p\subseteq R$. In fact $R$ is seminormal. A section of
$B$ satisfying \eqref{eq:glue} everywhere reduces modulo $I$ to
a polynomial in $y,z_2,\ldots,z_r$ belonging to $K(y^p,z_2,\ldots,z_r)$,
by the generic point of $V(I)$. Collecting powers of $y$ modulo
$p$ gives exactly $K[y^p,z_2,\ldots,z_r]$.

For $X=\Spec R$ take target $\AAf^1$. Prescribe $y$ off $V(I)$,
the unique $p$th root of the value of $y^p$ at closed points of
$V(I)$, and zero at its other points. These closed residue fields
are perfect. For each test in dimension greater than $r$ the
generic lift to $\Spec B$ extends by finiteness and has the
prescribed special value. No morphism $X^{\sn}\to\AAf^1$ has the
specified generic value since $y\notin R$. The extension at the
generic point of $V(I)$ has degree $p$. Here $\B_0(X)=B$ and
$B/R$ is free of rank $p-1$ over $R/I$, so $E_X$ consists of that
single point. For $r=1$ a failing arc sends $I$ to zero and
$y^p$ to $1+t$. Its generic output is zero but its special output
is one.
\end{example}

\begin{example}[Testing all smaller dimensions]\label{ex:count}
Even closed-point interpolation can fail if the component generic
point is omitted. Let $K$ be countable and algebraically closed,
$X=\AAf^d$ with $d\ge2$, and $Y=\AAf^1$. Enumerate the integral
hypersurfaces $H_n=V(p_n)$ without repetitions and enumerate all
polynomials $Q_n$, starting at $n=1$. Set $F_0=0$ and take
\[
 F_n=F_{n-1}+a_n\prod_{i<n}p_i,\qquad
                    F_n\not\equiv Q_n\pmod{p_n}.
\]
At most one scalar $a_n$ is forbidden. At each nongeneric point
use the eventual value of $F_n$, which exists since that point lies
on some $H_i$. Set the generic value to zero. The rule on each
$H_i$ is given by $F_i$, so every arc with nondominant generic
image passes. Yet every polynomial $Q_n$ disagrees at a closed
point of $H_n$. No morphism realizes even the closed values.
\end{example}

\section{Replacing all fields by one large field}\label{sec:two}

We prove Theorem~\ref{thm:two}. A morphism from the
seminormalization gives the stated pair by unique lifting from
$A$ and $C$. The difficulty is to descend an equivariant
$C$-valued rule to the residue fields occurring in \eqref{eq:prod}.

\begin{lemma}[A first coefficient]\label{lem:jet}
Let $K$ be perfect of characteristic $p>0$, let $Z$ be integral
of finite type over $K$ and $r\in K(Z)\setminus K(Z)^p$.
There is an arc with generic image the generic point of $Z$ for
which the induced embedding $K(Z)\hookrightarrow L$ sends $r$
to $c+t$ for some $c\in\Omega$.
\end{lemma}
\begin{proof}
The differential $dr$ over $K$ is nonzero since $K$ is perfect
\cite{PBasis}. Choose a smooth geometric point where $r$ is regular
and $dr$ is nonzero in the cotangent space. Such points exist
by generic smoothness of the variety over a perfect field, after
shrinking to the open where the differential does not vanish.
Over $\Omega$, $r-c$ with $c$ its value there is the first member
of a regular system of parameters. Identify the completed local
ring with a power series ring on these parameters. Substitute
the series of Lemma~\ref{lem:series} in order. The first image is
$t$ and independence gives dominance as in Lemma~\ref{lem:arc}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
First assume $K$ perfect. By Lemma~\ref{lem:series} the field $C$
has infinite transcendence degree over $K$. Every finitely
generated extension $F/K$ embeds in $C$, and any two embeddings
are conjugate under $\Aut_K(C)$. Indeed choose transcendence
bases of $C$ over the two images, match them and extend to
algebraic closures. The two bases have equal cardinality since
$F/K$ has finite transcendence degree.

For $x\in X$ put $F=\kappa(x)$ and fix an embedding $F\hookrightarrow C$.
The output of $v$ on the resulting point is fixed by
$\Aut(C/F)$. In an affine chart its coordinates lie in the
relative perfect closure of $F$ in $C$. Indeed transcendental
elements can be moved using a transcendence basis and any
algebraic element with another conjugate can be moved by
extending the corresponding embedding. This proves descent
in characteristic zero.

In characteristic $p>0$, if some coordinate $\beta$ is outside
$F$, choose the least $e>0$ with $r=\beta^{p^e}\in F$.
Then $r\notin F^p$. Apply Lemma~\ref{lem:jet} to the reduced
closure of $x$. Its arc gives another embedding of $F$ into
$C$ through $L$. Conjugacy and equivariance transport the
chosen coordinate to a $p^e$th root of $c+t$. But compatibility
with $j_\eta$ puts this coordinate in $L$, where $c+t$ has no
$p$th root. This contradiction proves descent also in positive
characteristic.

The descended point $f_x\in Y(F)$ is independent of the embedding
by equivariance. These points define a rule by \eqref{eq:prod}
with $f_C=v$. The two compatibility conditions, checked after
the inclusions $L,\Omega\subset C$, say that $u(a)$ satisfies
\eqref{eq:test}. Theorem~\ref{thm:disc} gives the morphism and
uniqueness at both endpoints recovers $u$. Finally $A$ and $C$
contain $K^{\perf}$ and the arrows are canonically over it.
In particular $\Aut_K(C)=\Aut_{K^{\perf}}(C)$ by uniqueness
of purely inseparable roots. Points over these algebras identify with points
of the base changes.
Applying the perfect-field result over that field proves the
general assertion.
\end{proof}

\begin{proposition}[An obstruction over imperfect fields]\label{prop:imperfect}
If $K$ is imperfect, no fixed finite family of reduced $K$-algebras
with all arrows between them makes restriction of point functors
fully faithful on normal affine schemes of finite type over $K$.
\end{proposition}
\begin{proof}
Choose $a\in K\setminus K^p$ and set $K_n=K(a^{1/p^n})$.
Each inclusion $K_n\subset K_{n+1}$ is strict, since
$T^{p^n}-a$ is irreducible. For a reduced test algebra $D$,
$\Hom_{K\text{-alg}}(K_n,D)$ has at most one element, by
uniqueness of $p^n$th roots. The subsets of the finite family
on which this set is nonempty decrease with $n$ and therefore
stabilize. For large $n$ the projection
$\Spec K_{n+1}\to\Spec K_n$ thus induces an isomorphism of
restricted functors. It is not an isomorphism of schemes.
A fully faithful functor reflects isomorphisms. Taking the product
with $\AAf^1_K$ gives the same obstruction in positive dimension.
\end{proof}

\begin{remark}[The individual objects]\label{rem:alone}
Already for $X=Y=\AAf^1$ over a perfect field, equivariance on
$C$ alone permits the indicator of transcendence over $K$.
On $A$ alone the operation $x(t)\mapsto x(t)-x(0)$ commutes
with every $K$-algebra endomorphism of $A$. Such an endomorphism
acts by an automorphism on $\Omega$ and sends $t$ into $(t)$. If its image
had nonzero residue, some unit $t-c$ with
$c\in\Omega^\times$ would map to a nonunit. The two operations
vanish on all constants in $\Omega$ and are nonzero somewhere,
so neither comes from a polynomial. This comparison concerns
the two specified objects taken separately.
\end{remark}

\section{Finite stratifications and one ultrapower}\label{sec:ultra}

Call a rule \emph{stratified} if a finite partition of $X_{\red}$
into reduced locally closed subschemes carries morphisms to $Y$
inducing the rule on all fields. Existence of some natural rule
already implies existence of some stratified one. Spread one
value from each component generic point to disjoint dense opens
and repeat on the reduced complement. This construction need not
preserve a prescribed rule.

For an ultrafilter $\D$ and $x_i\in X(F_i)$ put $F=\prod_\D F_i$,
with $K$ embedded diagonally. To form $[x_i]\in X(F)$ choose
an affine chart containing the inputs on a $\D$-large set.
Membership in an overlap is a finite union of principal-open
conditions, and transition maps are locally fractions there.
This makes the construction independent of the chart. It also
shows that morphisms and finite locally closed partitions commute
with ultraproducts. We use only these elementary properties of
ultraproducts. For broader categorical connections between
ultraproducts and definability see \cite{Makkai}.

\begin{lemma}[A sequence approaching a generic point]\label{lem:seq}
Let $U$ be integral affine of finite type over $K$. Every dense
set of closed points contains a sequence $z_i$ on which each
nonzero $a\in K[U]$ vanishes only finitely often.
\end{lemma}
\begin{proof}
Exhaust $K[U]$ by increasing finite-dimensional $K$-spaces $E_m$
using total degree in finitely many generators. At step $j$,
for each $m\le j$ and each subset of earlier indices, consider
the subspace of $E_m$ vanishing at those points. Whenever it is
nonzero choose one nonzero member. Avoid the zeros of all these
finitely many members. Density and irreducibility permit this.
In any subsequence of indices at least $m$, the common kernel on
$E_m$ drops in dimension at each step until zero. Thus at most
$\dim_K E_m-1$ indices $j\ge m$ annihilate any fixed nonzero
element of $E_m$. This works over uncountable $K$ as well.
\end{proof}

\begin{theorem}[One input field and one ultrapower]\label{thm:ultra}
For a prescribed field rule the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item It is stratified.
\item Its graph, the subset $\{(x,f_x):x\in|X|\}$ of
$|X\times_KY|$ of images of the canonical pairs, is constructible.
\item It commutes with all ultraproducts of fields with inputs.
\item For one fixed nonprincipal ultrafilter $\D$ on $\NN$ and
every sequence $x_i\in X(\Omega)$ one has
\begin{equation}\label{eq:ultra}
  f_{\Omega^\NN/\D}([x_i])=[f_\Omega(x_i)] .
\end{equation}
\end{enumerate}
Any one such $\D$ suffices. Among rules satisfying this test the
values on $X(\Omega)$ determine all field values.
\end{theorem}
\begin{proof}
A stratification gives a finite union of constructible graphs
by Chevalley's theorem. Conversely, on an integral closed
subscheme $Z$ spread $f_{\eta_Z}$ to a morphism $h$ on a dense
open $U$ of $Z$. The preimage of the stated graph under
the map $U\to X\times_KY$ given by the inclusion and $h$
is the agreement locus, since two $\kappa(x)$-rational points
in the fibre with the same underlying point coincide. If constructible, this locus contains an open
neighbourhood of $\eta_Z$. Noetherian induction proves (i).
The chart description gives (i) $\Rightarrow$ (iii)
$\Rightarrow$ (iv).

Assume (iv) and take $Z,h,U$ as above, with $U$ affine.
If the closed points of disagreement are dense in $U$, choose
a sequence among them by Lemma~\ref{lem:seq}, lifting each point
to $\Omega$. Their ultraproduct has image $\eta_Z$ because
$K[U]\to\Omega^\NN/\D$ is injective by cofinite nonvanishing.
Thus $f$ and $h$ agree at the ultraproduct input by naturality,
but their outputs along the sequence are unequal at every index.
Equality is detected by the diagonal, a constructible condition,
contradicting \eqref{eq:ultra}.

Shrink $U$ to obtain agreement at all its closed points. For
any $s\in U$, apply Lemma~\ref{lem:seq} on an affine open of the
reduced closure of $s$ in $U$, with all closed points as the
dense set. These are closed in $X$, since $X$ is of finite type
over $K$. A sequence of their $\Omega$-lifts has ultraproduct
with image $s$. This time \eqref{eq:ultra} gives agreement at
$s$ after a field extension, hence already over $\kappa(s)$.
Induct on the reduced complement. The same approximation at each
$s$ proves the last assertion for two passing rules.
\end{proof}

\begin{proposition}[Which fixed fields suffice?]\label{prop:field}
For a $K$-field $E$, the test \eqref{eq:ultra} with $E$ in place
of $\Omega$ characterizes stratified rules on a fixed $X$ for
every finite type target if and only if all but finitely many
closed $x\in X$ admit a $K$-embedding $\kappa(x)\hookrightarrow E$.
Uniformly in $X$, this amounts to admitting embeddings of all
finite extensions of $K$.
\end{proposition}
\begin{proof}
Remove the finitely many exceptional closed points, apply the
preceding proof on the complement using $E$-lifts, and add the
exceptions as singleton strata. Conversely if the set $H$ of
missed closed points is infinite, take its indicator in $\AAf^1$
using \eqref{eq:prod}. No $E$-point or ultrapower of such inputs
can land at any $h\in H$, since membership in that fixed closed
point is a finite system of conditions. The test passes. The closure of $H$ has a positive-dimensional component. If
$H$ were constructible it would contain the generic point of
that component.
This contradicts stratifiability. For the uniform assertion,
if a finite extension $K'/K$ is missed, take $X=\AAf^1_{K'}$
as a $K$-scheme. All its infinitely many closed points are missed.
\end{proof}

\begin{theorem}[One dimension for stratified rules]\label{thm:strat}
Let $Y$ be separated and $f$ stratified. If an integer $j\ge1$
is at most the dimension of every positive-dimensional component
of $X$, then testing only arcs of generic image dimension $j$
suffices for agreement everywhere with a unique morphism from
$X^{\sn}$. In particular one may always take $j=1$. On an
integral source of positive dimension any one positive dimension
up to $\dim X$ suffices.
\end{theorem}
\begin{proof}
Take the graph closures in $X_{\red}\times_K\overline Y$ used
in Theorem~\ref{thm:partial}. On each positive-dimensional graph
component $G$ there is a dense open $V$ over which projection is
an isomorphism to an open of the source component and the rule
is its second projection. This follows by taking the stratum
containing the component generic point.

Through every $z\in G(\Omega)$ there is an integral
$j$-dimensional subvariety over $\Omega$ meeting $V_\Omega$
inside a neighbourhood of $z$. Indeed, work on an affine open
of a reduced geometric component through $z$, of dimension $r$.
Apply finite Noether normalization to $\AAf^r_\Omega$. The image
of the bad closed set is proper. Choose an affine $j$-plane
through the image of $z$ not contained in that set. An irreducible
component of its inverse image through $z$ has dimension at least
$j$ by the height theorem, and maps onto the plane by finiteness.
Take its reduced structure. Apply Lemma~\ref{lem:arc} over
$\Omega$ on this subvariety. Its generic point projects to a
point of dimension $j$ on $X$, since projection on $V$ is an
isomorphism and $\Omega/K$ is algebraic. Thus the single
tested dimension yields \eqref{eq:graph} at $z$. Zero-dimensional
components already have that property.

As before, $\Gamma$ misses the boundary and is finite and
universally injective over $X_{\red}$. On each reduced stratum,
the graph of its morphism factors through $\Gamma$ since it
does so at all geometric closed points and $\Gamma$ is closed.
This gives a rational lift over every residue field. Consequently
$\Gamma\to X_{\red}$ is subintegral and $X^{\sn}\to\Gamma\to Y$
induces the prescribed rule.
\end{proof}

\begin{example}[Why separation enters the partial test]\label{ex:double}
Let $X=\AAf^2$ with coordinates $x,y$ and let $Y$ be the affine
line with doubled origin, obtained by gluing two lines away from
zero. Use the coordinate $x$ in the first chart except at
$(0,0)$, where the rule takes the second origin. This is stratified.
Every dominant arc passes, using the chart of its special output,
since its generic $x$ is nonzero. The inverse image of the second
chart is $D(x)\cup\{(0,0)\}$, which is not open. Thus no morphism
induces the rule.
\end{example}

\subsection*{Two local examples}

\begin{example}[Why the source changes]\label{ex:cusp375}
On the cusp $v^2=u^3$, output $[v/u:1]$ for $u\ne0$ and $[0:1]$
at the origin. Over every field and over $A$ the unique element $s$
with $s^2=u,\ s^3=v$ exists by integral closedness. For $u\ne0$
it is $v/u$ in the fraction field. Its uniqueness
gives naturality. No morphism of the cusp to $\mathbb P^1$ induces
the rule, since $s$ is absent from $K[s^2,s^3]_{(s^2,s^3)}$.
Indeed multiplying by a denominator with nonzero constant term
would leave a nonzero linear term. The normalization line realizes
the rule. Its map is finite and an isomorphism away from the cusp,
with a single rational point over the cusp, hence subintegral.
It is therefore the seminormalization.
\end{example}

\begin{example}[Two branches at a node]
In characteristic different from two, on the integral curve $y^2=x^2(1+x)$, prescribe $[y:x]$ off
the origin and any fixed value there in $\mathbb P^1(K)$.
The square root of $1+t$ with constant term $1$ exists by
Hensel lifting. The two arcs $x=t$, $y=\pm t\sqrt{1+t}$ are dominant and
give distinct limits $[1:1]$ and $[-1:1]$. No choice at the
origin passes the test. Here the graph separates two points
over the node, whereas the cusp has just one point above its
singularity, with nonreduced fibre.
\end{example}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
OpenAI's ChatGPT assisted with literature searches, comparisons
with related work, developing and checking mathematical arguments,
constructing examples, computational checks and editing the exposition.

\end{document}